\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=27mm,bottom=28mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{
 pdftitle={Monochromatic cliques from binary pairings},
 pdfauthor={Mack Grenfell},
 pdfsubject={AI-generated mathematics and text prepared with OpenAI Codex. No human or peer review. No priority claim.},
 pdfkeywords={Ramsey theory, binary pairings, tournaments, random matrices},
 linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}
 {-3ex plus -1ex minus -.2ex}{1.35ex plus .2ex}{\normalfont\large\bfseries\color{coal}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}
 {-2.5ex plus -.8ex minus -.2ex}{1ex plus .2ex}{\normalfont\normalsize\bfseries\color{coal}}}
\makeatother
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\F}{\mathbb F_2}
\newcommand{\cP}{\mathcal P}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\rk}{rank}
\newcommand{\para}[1]{\par\smallskip\noindent{\color{coal}\bfseries #1.}\enspace}
\DeclareMathOperator{\Var}{Var}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Monochromatic cliques\\from binary pairings\par}
\vspace{8pt}
{\large Mack Grenfell\hfill{\normalsize 20 December 2026}\par}
\endgroup\vspace{10pt}

\noindent\begingroup\small\textbf{Abstract.}
In Brada\v{c}'s ordered construction each vertex receives a pair of
binary vectors with dot product one. We allow any tournament to order
the two cross pairings on each edge and any common randomized rule to
read them. In dimension $k-1$ the sharp worst-case threshold for a
monochromatic $K_k$ is $(k/e)2^{(k-1)/2}$, even for rules varying with
$k$. The proof constructs a distribution on clique labels by factoring
a singular matrix. When three input states have appreciable weight,
we show that with high probability the minor left by deleting a fixed
vertex allows singularity to be forced on just two incident edges.\par\endgroup

\section{The threshold}
Write $d=k-1$, $m_t=\binom t2$ and $n_*=(k/e)2^{(k-1)/2}$.
Independently at each vertex $i\in[n]$ draw a uniform label
\[
 z_i=(a_i,b_i)\in\cP=\{(a,b)\in(\F^d)^2:a^\top b=1\}.
\]
Fix a tournament $T$ on $[n]$ and a function $w:\F^2\to[0,1]$.
Given the labels, colour the edges independently. On $i\to j$ the
probability of red is $w(a_i^\top b_j,a_j^\top b_i)$ and the remaining
probability gives blue. Let $H$ denote the existence of a monochromatic
$K_k$.

\begin{theorem}\label{thm:main}
For every fixed $0<\eps<1$, as $k\to\infty$,
\[
 \inf_{T,w}\PP(H)\longrightarrow
 \begin{cases}
  1 & \text{if } n\ge(1+\eps)n_*,\\
  0 & \text{if } n\le(1-\eps)n_*.
 \end{cases}
\]
The transitive tournament with $w(x,y)=1-x$ attains the second limit.
\end{theorem}

The choices may vary with $n,k$ and are made before sampling. Above
the threshold the supremum of the failure probabilities tends to zero.
Individual rules can succeed earlier, as a constant rule does at $n=k$.

The ordered model and the lower side are due to Domagoj Brada\v{c}
\cite[\S3, Lemma~3.1 and proof of Theorem~1.5]{B}. We give the
rank count below to fix the normalization. For each nonzero $a$ the
functional $b\mapsto a^\top b$ takes each value $2^{d-1}$ times.
Thus
\[
 V=|\cP|=(2^d-1)2^{d-1}.
\]
The count $(2^d-1)(2^{d-1}-1)$ displayed in that lemma counts
orthogonal pairs with both vectors nonzero, since only the zero fibre
loses $b=0$.

\para{Proof outline}
To prove the first limit we give each proposed clique a weight of mean one.
The weight comes from a law on successful samples whose restrictions
to $\ell$ vertices cost little more than $2^{m_\ell}$ in likelihood.
The dimension forces a singular pairing matrix on $k$
vertices. We arrange singularity while retaining sufficiently many
independent rows and columns to control every restriction.

\newpage
\section{The ordered example}
Direct edges from earlier to later and use blue on first bit one.
On any $k$ positions the matrix $M=(a_i^\top b_j)$ has rank at most
$d$. A red clique would make it lower triangular with unit diagonal,
which is impossible.

For blue, expose the positions in order. At step $h$ we need
$a_i^\top b_h=1$ for $i\le h$. If the rank of the $a_i$ increases
to $r$, there are at most $2^d$ choices for $a_h$ and $2^{d-r}$
for $b_h$, by the $r$ independent equations. If it stays at $r$,
there are at most $2^r$ choices for $a_h$ and again at most $2^{d-r}$
for $b_h$. Choosing the increases gives, for final rank $t=k-j$,
at most
\[
 \binom kt 2^{dk+dt-t(t+1)/2}
\]
sequences. Dividing by $V^k$ gives
$(1-2^{-d})^{-k}\binom kj 2^{-m_k+(3j-j^2)/2}$.
Throughout, $\log$ has base two. Since $\binom kj\le k^j$, completing
the square in $j$ bounds the sum by $2^{-m_k+O(\log^2 k)}$.
For $n\le(1-\eps)n_*$ we have
$\binom nk2^{-m_k}\le(en/k)^k2^{-m_k}\le(1-\eps)^k$.
The expected number of blue cliques therefore tends to zero.

\section{A criterion for the upper bound}\label{sec:crit}
Take only the first $n=\lceil(1+\eps)n_*\rceil$ vertices, restricting
the given tournament. Put
\[
 L=\lceil20\log k\rceil,\qquad s=10L,\qquad B=\lceil10s\log k\rceil.
\]
For any vertex set $K$ let $P_K$ be the law of its labels and internal
colours. For $|K|=k$ we seek a law $Q_K\ll P_K$ supported on a
monochromatic clique. For $I\subseteq K$ let $R_{K,I}$ be the ratio
of the marginal probabilities under $Q_K$ and $P_K$ on $I$, set to
zero off the support of $P_I$.

\begin{lemma}\label{lem:overlap}
It suffices that, uniformly for $|I|=\ell\ge1$,
\begin{equation}\label{eq:bound}
 \sup R_{K,I}\le
 2^{m_\ell+O(\log^5 k)+2L(k-\ell)\ind_{\{\ell>s\}}}.
\end{equation}
\end{lemma}
\begin{proof}
Average $R_{K,K}$ over all $K$ on the sampled graph to obtain $X$ of
mean one. For two sets meeting in $I$, the remaining observations are
conditionally independent given the shared labels and internal colours.
The conditional means are the marginal ratios, so the expected product
is $\E_{Q_K}R_{K',I}\le\sup R_{K',I}$, and equals one for disjoint sets.

For two independent uniform $k$-sets, the chance of overlap $\ell$
is at most $\binom k\ell(k/n)^\ell\le(k^2/n)^\ell$ by a union bound.
For $1\le\ell\le k/2$, multiplying by \eqref{eq:bound} gives log at most
\[
 -\ell(k-\ell)/2+O(\ell\log k+\log^5 k)+\ell(k-\ell)/5,
\]
since $2L\le\ell/5$ when the correction occurs. These terms sum to
$o(1)$ after exponentiation. For $\ell=k-j\ge k/2$ use instead
\[
 \frac{\binom kj\binom{n-k}j}{\binom nk}\le\frac{(kn)^j}{\binom nk},
 \qquad \frac{2^{m_k}}{\binom nk}=O(\sqrt{k})(1+\eps)^{-k},
\]
by Stirling and $k^2/n=o(1)$. Since
$m_{k-j}-m_k+j(k-1)/2=-j(k-j)/2$, the contribution is at most
\[
 O(\sqrt{k})(1+\eps)^{-k}
 2^{-j(k-j)/2+O(j\log k+\log^5 k)}.
\]
This sums to $o(1)$ including $j=0$. Thus $\Var X=o(1)$ and with
probability tending to one $X>0$, which implies $H$.
\end{proof}

\newpage
\section{From matrices to clique labels}\label{sec:mat}
Interchange colours if needed, replacing $w$ by $1-w$, so that
$p=\frac14\sum_{x,y}w(x,y)\ge1/2$. Define $\nu$ and order its masses by
\[
 \nu(x,y)=\frac{w(x,y)}{4p},\qquad
 \nu_1\ge\nu_2\ge\rho=\nu_3\ge\nu_4.
\]
Break ties arbitrarily. Every atom is at most $1/(4p)\le1/2$.
Consider a binary matrix $M$ on $K$ with unit diagonal and independent
pairs of opposite entries.

Call $M$ good if its nullity is between $1$ and $L$ and no nonempty
sum of at most $s$ rows or at most $s$ columns vanishes. Suppose
\begin{equation}\label{eq:cost}
                   \PP(M\text{ good})\ge 2^{-O(\log^5 k)}.
\end{equation}
Condition on goodness and factor $M=CD^\top$ with $C,D$ of full
column rank $r=\rk M\le d$, using a basis of the column space and
the coordinates of all columns. Pad the rows of both factors by
zeros to length $d$, regarding them as vectors $a_i,b_i$. Then
$a_i^\top b_j=M_{ij}$. The $a_i$ have precisely the relations of the
rows of $M$ since $D$ has independent columns, and likewise the $b_i$
have the relations of the columns. Apply a uniform $g\in GL(d,2)$
to all $a_i$ and $g^{-\top}$ to all $b_i$. This preserves all pairings.

\para{The cost of prescribed labels}
Fix $\ell$ labels with respective span dimensions $\ell-u,\ell-v$
for their two components. On the support we have $u,v\le L$ and
$u=v=0$ for $\ell\le s$. Given a compatible matrix, the maps producing
the prescription form a coset of a stabilizer. A stabilizing $g$
has $g-I$ zero on the first span and its image orthogonal to the
second, since $g^{-\top}b=b$ is equivalent to $g^\top b=b$.
There are at most $2^{(d-\ell+u)(d-\ell+v)}$ such linear differences.
Counting independent columns gives
$|GL(d,2)|=2^{d^2}\prod_{h=1}^d(1-2^{-h})\gg2^{d^2}$.
Relative to the original label probability $V^{-\ell}$ the cost is
therefore at most
\begin{equation}\label{eq:orbit}
 O(1)2^{(2d-1)\ell-d^2+(d-\ell+u)(d-\ell+v)}
 =O(1)2^{2m_\ell+(d-\ell)(u+v)+uv}.
\end{equation}
The last two terms in the exponent are bounded above by
$2L(k-\ell)\ind_{\{\ell>s\}}+L^2$, even for $\ell=k$.

\para{Three or more substantial states}
If $\rho\ge k^{-2}$, sample $(M_{ij},M_{ji})$ from $\nu$ in the
order $i\to j$ of $T$ and prescribe all colours red. Given the
$\ell$ labels, write $A$ for the product of their internal red
probabilities. The probability of the required internal entries
before conditioning is exactly $(4p)^{-m_\ell}A$. Thus $A=0$ gives
no mass. For $A>0$ multiply \eqref{eq:orbit} by this probability and
by $1/\PP(M\text{ good})$, then divide by $A$ for the
actual colours. The factor $2^{2m_\ell}$ becomes
$p^{-m_\ell}\le2^{m_\ell}$, proving \eqref{eq:bound}.
This cancellation uses the conditional independence of the colours.

\para{Two dominant states}
If $\rho<k^{-2}$, let $D_0$ consist of the two heaviest states.
Both masses are at least $1/2-2k^{-2}$ since the other two sum to
at most $2k^{-2}$. On $D_0$ we have $w\ge1-4k^{-2}$, and outside
it $w\le4k^{-2}$. Thus we may use the deterministic rule red on
$D_0$ and blue elsewhere to construct labels, and prescribe its
clique colour. On any $\ell$ sites this increases the label likelihood
bound by at most $(1-4k^{-2})^{-m_\ell}=O(1)$ when colours are included.

If the states in $D_0$ agree in one coordinate, target the colour for
value one there. Fix that entry to one on each edge and draw the
opposite entries independently fair. The required internal entries
have probability at most $2^{-m_\ell}$, so \eqref{eq:orbit} and
\eqref{eq:cost} give \eqref{eq:bound}. Otherwise $D_0$ is a parity
class. We target even parity in Section~\ref{sec:polar}.

\section{Rank and short relations}\label{sec:rank}
We prove estimates common to the two matrix laws. First we need a
bound that permits dependence between opposite entries.

\begin{lemma}\label{lem:kernel}
Let $F$ be an $r$ by $r$ binary matrix with fixed diagonal and
independent unordered pairs of entries, each pair having maximum atom
at most $1/2$. Then $\E|\ker F|\le2(r+1)$.
\end{lemma}
\begin{proof}
Each pair law is a mixture of uniform laws on two distinct states.
Indeed, double the four masses to obtain a point of $[0,1]^4$ with
sum two. If some coordinate is fractional, so is another. Perturb
these two in opposite directions until one hits a boundary, expressing
the point as a convex combination of the two endpoints. Iteration
gives zero-one vectors with two ones.

Choose the mixture components independently and condition on them.
Each pair now has one fair bit which varies one entry or both.
Direct an arc from row to column at one varying entry of each pair.
For $S\subseteq[r]$, let $J$ be the vertices with an arc into $S$.
In $F\ind_S=0$ the rows in $J\setminus S$ each use a separate fair
bit on the cut, giving a factor $2^{-|J\setminus S|}$.
The equations in $S$ involve only internal pairs. For each pair
$i,j\in S$ the coefficient column of its bit is $e_i$, $e_j$ or
$e_i+e_j$ in these equations. The left kernel of the coefficient
matrix has dimension at most one. Indeed if coordinate $i$ is ever
nonzero there, the column for $i,j$ cannot be $e_i$, so on this
kernel every other coordinate is either zero or equal to coordinate
$i$. Hence
\[
 \PP(F\ind_S=0)\le 2^{1-|S\cup J|}.
\]
This holds also for $S=\varnothing$. Summing the bound and multiplying
by $2^{r-1}$ counts disjoint pairs $S,Z$ with $Z$ outside $S\cup J$,
that is, all arcs across this cut go from $S$ to $Z$. For each fixed
union the admissible first parts are nested, since incomparable
parts force opposite directions between vertices in their two
differences. There are at most $r+1$ choices per union. Dividing
$(r+1)2^r$ by $2^{r-1}$ proves the claim.
\end{proof}

\para{Choosing directions}
In the deterministic projection case direct an arc at every free entry.
For $\rho\ge k^{-2}$ choose a coordinate distinguishing the two most
probable states of $\nu$. Since $\nu_1\le1/2$ we have $\nu_2\ge1/6$.
In this coordinate both bit values therefore have probability at least
$1/6$. On each pair direct an arc from row to column at the chosen
entry. Thus when the two states agree on the first bit, these arcs
\emph{reverse} $T$. In both cases the selected entries have maximum
atom at most $5/6$ and the arcs form a tournament $D$.

Let $W$ consist of vertices of indegree or outdegree below $B$ in
$D$, and $U=K\setminus W$. If $h$ vertices have small outdegree
then $\binom h2<hB$ for $h>0$ by counting their internal arcs,
and similarly for indegree. Hence $|W|\le4B$. Since $B=O(\log^2 k)$,
$|U|=k-O(\log^2 k)$, so $U$ is nonempty for all sufficiently large $k$.

\begin{lemma}\label{lem:bad}
Conditional only on fixing the principal square $M[W,W]$ to any
attainable invertible value, the probability of nullity above $L$
or a nonempty vanishing sum of at most $s$ rows or columns is
$o(k^{-6})$.
\end{lemma}
\begin{proof}
For nullity, reveal also the two rectangles between $U$ and $W$.
Eliminating the invertible square leaves on $U$ the Schur complement
\[
 M[U,U]-M[U,W]M[W,W]^{-1}M[W,U]
\]
with the same nullity. This is an independent-pair matrix translated
by a fixed matrix, so the pair atom bound remains valid.
Lemma~\ref{lem:kernel} and Markov's inequality bound the probability
by $2(k+1)2^{-L}=o(k^{-6})$.

For short sums condition on the square alone. A relation supported
in $W$ is impossible. For a proposed row support $S$ meeting $U$,
$|S|\le s$, choose $i\in S\cap U$. At least $B-s$ arcs go from $i$
to columns outside $S$. In each such column the sum includes the
chosen entry independently of the other summands, and distinct
outside columns use disjoint sets of unordered pairs. Thus its
probability of vanishing in all these columns is at most
$(5/6)^{B-s}$. Use incoming arcs for column sums. The union bound
$2s k^s(5/6)^{B-s}=o(k^{-6})$ follows from $B\ge10s\log k$.
\end{proof}

\section{Forcing singularity}\label{sec:sing}
We finish \eqref{eq:cost} for both matrix laws. An empty exceptional
square is understood to be invertible.

\subsection{Three states and a fixed vertex}
Suppose $\rho\ge k^{-2}$. The heaviest three states contain $00$ or
both $01$ and $10$. In the first case use $00$ everywhere inside
$W$ to get the identity. In the second use $01$ and $10$ to get
a unit triangular square in a fixed ordering of $W$, swapping the
states where necessary. Fixing this square has probability at least
$\rho^{m_{|W|}}\ge 2^{-O(\log^5 k)}$.

Choose $i\in U$ before revealing any further pairs. Write it last and
expose the complementary principal minor $A$, so that
\[
 M=\begin{pmatrix}A&v\\ u^\top&1\end{pmatrix},\qquad
 \det M=\det A+u^\top(\adj A)v.
\]
Here and below determinants are over $\F$. The conditional probability
that $A=I$ is at most $(5/6)^{m_{|U|-1}}$ by the selected entries
inside $U\setminus\{i\}$.

If $\adj A=0$ then $A$ is singular and every border works. Otherwise,
for $A\ne I$ the adjugate has an off-diagonal one. Indeed, for
invertible $A$ a diagonal inverse over $\F$ would be the identity.
For singular $A$ any nonzero diagonal entry of a diagonal adjugate
would force the corresponding column of $A$ to vanish by
$A\adj A=0$, contradicting the unit diagonal.

Take $a\ne b$ with $(\adj A)_{ab}=1$, chosen using $A$ alone.
Reveal the border except for $(u_a,v_a)$ and $(u_b,v_b)$.
On each of these edges the three heaviest states in border order
are a three-element subset of $\F^2$, possibly transposed, with
individual masses at least $\rho$. Every such subset contains
two states differing only in the first bit and two differing only
in the second. Use the first variation on edge $ia$ and the second
on $ib$. This fixes $v_a,u_b$ while varying $u_a,v_b$ separately,
regardless of either edge direction. The sum in $\F$ of the four
determinants is the coefficient of $u_av_b$, namely one. Some choice
therefore gives determinant zero. Independence gives it probability
at least $\rho^2$.

Conditional on the square alone the singularity probability is
thus at least $(1-o(1))k^{-4}$. Subtracting the exceptional probability
in Lemma~\ref{lem:bad} and restoring the cost of the square proves
\eqref{eq:cost}.

\newpage
\subsection{One fixed entry per pair}
One entry per pair is fixed to one. Its opposite is independently fair.

\para{Adding a vertex}
For a principal square $A$ already invertible write $R=A^{-1}$ and
border it as above. Write $X$ for the indices where $u$ is free
and $Y$ for their complement, where $v$ is free.
For nonempty $A$ the polynomial $u^\top Rv$ in the free bits is
nonconstant. If $R[X,Y]\ne0$ it has a mixed term. Otherwise both
diagonal blocks of $R$ are invertible by block triangularity. The
linear coefficients on $u_X$ and $v_Y$ are respectively
$R[X,X]v_X$ and $R[Y,Y]^\top u_Y$. The fixed vectors $v_X,u_Y$
are all ones, so at least one coefficient is nonzero.
This multilinear polynomial takes both values. In fact from any
input it can be changed by flipping at most two bits. Translate
the input to zero, subtract the constant term and turn on just
the variables in a nonzero monomial of minimum degree.

Starting from a single diagonal one, choose the value zero at each
addition to obtain an invertible square on $W$, since the bordered
determinant is $1+u^\top Rv$. Fix such a square at probability
$2^{-m_{|W|}}$.

\para{Changing at most three entries}
We claim that every invertible completion $M$ can be made singular by
flipping at most three free bits outside the fixed square. Write
$N=M^{-1}$. If no single such flip works, the cofactor identity gives
$N_{ba}=0$ at each mutable free position $(a,b)$. In particular the
off-diagonal support of $N[U,U]$ lies in $D[U]$. If $N_{ii}=1$ for
some $i\in U$, deleting $i$ gives an invertible principal minor by
the cofactor formula. Adding $i$ back, the preceding polynomial can
be changed from zero to one by at most two flips, as required.

It remains that every diagonal entry of $N[U,U]$ is zero. This block
is invertible, being the inverse of the Schur complement of $M[W,W]$
by block elimination. A nonzero permutation term of its determinant
therefore yields a cycle on a set $C\subseteq U$ with cyclic successor
$\sigma$ satisfying $N_{x,\sigma(x)}=1$. These are tournament arcs,
so $h=|C|\ge3$.

On $C$ draw an arc $x\to y$ when $(\sigma(x),y)$ is free.
There are no loops since $(x,\sigma(x))$ is free. Permuting the rows
preserves the count $\binom h2$ of arcs. The arcs $x\to\sigma^2(x)$
contain a directed cycle since $\sigma^2$ is a fixed-point-free permutation of $C$.
There is a cycle of length at most three,
since in the absence of two-cycles the count forces a tournament,
and a chord between the first and third vertices of a longer shortest
cycle would shorten it in either orientation.

To convert this cycle to flips, form a directed graph on the free
positions inside $U$. Put an arc from $(a,b)$ to $(c,f)$ when
$N_{bc}=1$. Consecutive arcs $x\to y$, $y\to z$ of the cycle just
found yield adjacent positions $(\sigma(x),y)$, $(\sigma(y),z)$
since $N_{y,\sigma(y)}=1$. These positions give a cycle of length
at most three. Take a shortest cycle in the position graph. On its
vertices the adjacency matrix is a cyclic permutation matrix $P$,
as any extra arc would give a shorter cycle. Write $E,F$ for the
matrices whose successive columns are the unit vectors at the row
and column indices of these positions. Then $F^\top NE=P$, and
flipping the positions gives
\[
 \det(M+EF^\top)=\det M\det(I+F^\top NE)=0.
\]
The identity follows by eliminating either diagonal block of
$\left(\begin{smallmatrix}M&E\\ F^\top&I\end{smallmatrix}\right)$,
and $I+P$ kills the all-ones vector. This proves the claim.

The remaining free bits are uniform. Hamming balls of radius three
about singular completions cover their cube, so conditional
singularity probability is at least
$\bigl(\sum_{j=0}^3\binom{m_k}j\bigr)^{-1}=\Omega(k^{-6})$.
Lemma~\ref{lem:bad} and the probability of the fixed square give
\eqref{eq:cost} also in this case.

\newpage
\section{The symplectic case}\label{sec:polar}
It remains to construct a clique of even parity for the deterministic
comparison of Section~\ref{sec:mat}. On $\F^{2d}$ put
\[
 q(a,b)=a^\top b,\qquad
 [z,z']=q(z+z')+q(z)+q(z')=a^\top b'+a'^\top b.
\]
This alternating form is nondegenerate, as testing each coordinate
vector shows. Even parity says exactly that the bracket vanishes.
A uniform vector has $q=1$ with probability $(1-2^{-d})/2$ by our
count of $V$.

Let $G$ be the event that the $k$ labels have pairwise zero brackets,
span dimension $d$, and no nonempty vanishing sum of at most $s$
labels. We take the original label law conditioned on $G$.

\para{The size of the event}
Suppose $t$ independent mutually orthogonal labels with $1\le t\le d$
span $S$. Then $S\subseteq S^\perp$ and $\dim S^\perp=2d-t$.
Addition of a previous label exchanges the two values of $q$ on both
spaces, by the polar identity. Exactly half of each space has $q=1$.
Consequently the next uniform label lies in $S^\perp$ with probability
\[
 c_t=\frac{2^{-t}}{1-2^{-d}},
 \qquad
 \PP(z_{\rm new}\in S\mid z_{\rm new}\in S^\perp)
       =2^{-2(d-t)}.
\]
Use $c_0=1$. Require the first $d$ labels to be independent and
mutually orthogonal. At $t=d$ we have $S^\perp=S$. Conditional on the
last label lying there, it is uniform among $2^{d-1}$ possibilities.
At most $\sum_{h=0}^{s}\binom dh\le(s+1)d^s=o(2^{d-1})$ are sums
of at most $s$ basis labels, which we exclude. We obtain
\[
 \PP(G)\ge(1-o(1))\prod_{t=0}^{d}c_t
                 \prod_{j=1}^{d-1}(1-2^{-2j})\gg2^{-m_k},
\]
since the latter product has a positive limit.

\para{Arbitrary shared sites}
Fix $\ell$ labels extendible to $G$. Their rank is either $\ell$ or
$\ell-1$, as the entire list has a one-dimensional relation space.
In the first case they extend to a basis drawn from the list. There
are at most $k$ choices for the one omitted position. For each choice
expose the additional basis labels first, then the omitted label.
Requiring orthogonality at every step and independence through the
basis gives conditional probability at most
\[
 \prod_{t=\ell}^{d}c_t=O(2^{-m_k+m_\ell})
\]
for that choice, since $(1-2^{-d})^{-k}=O(1)$.
In the second case $\ell>s$. Choose a basis of the given labels.
All $k-\ell$ remaining labels must extend this basis to dimension $d$,
so the corresponding upper bound is
\[
 \prod_{t=\ell-1}^{d-1}c_t
 =O(2^{-m_d+m_{\ell-1}})
 =O(2^{-m_k+m_\ell+k-\ell}).
\]
Empty products are one. Dividing these conditional bounds, including
the factor $k$ in the first case, by $\PP(G)$ gives the marginal
label likelihood. Prescribing the even-parity colour costs only the
bounded factor already proved in Section~\ref{sec:mat}. This verifies
\eqref{eq:bound} in the last case.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
For every $K$ the construction uses only the restriction of $T$ to
$K$ and the common rule. When $\rho\ge k^{-2}$ the fixed border
gives \eqref{eq:cost}. When $\rho<k^{-2}$, we use either the
three-flip argument for the coordinate on which the dominant states
agree or the symplectic construction above. All constants in
\eqref{eq:bound} are independent of $T$ and $w$. Lemma~\ref{lem:overlap}
therefore gives the first limit, and Section~2 gives the second.
\end{proof}

\section*{Provenance and verification}
The mathematics and text of this preprint were generated with AI. OpenAI Codex prepared it
from private algebraic notes, an audit and an AI referee report.
The report supplied the fixed-vertex argument in
Section~\ref{sec:sing}. The ordered construction and lower bound
are credited above to Brada\v{c}. Local Lean checks cover the nesting
of cuts and algebraic identities for the change of measure, the
stabilizer exponent and large overlaps. Finite computations tested the
adjugate argument for binary matrices with unit diagonal through
order four. The theorem has not been formally
verified. There has been no human review or peer review, and no
priority claim is made.


\begingroup\small
\begin{thebibliography}{9}
\bibitem{B} Domagoj Brada\v{c}, \emph{Off-diagonal Ramsey numbers},
\href{https://arxiv.org/abs/2605.28793v3}{arXiv:2605.28793v3},
\S3, Lemma~3.1 and proof of Theorem~1.5.
\end{thebibliography}
\endgroup
\end{document}